\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{A Sharp Nine-Piece Borsuk Partition Near the Jung Radius in Dimension Eight}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
There are absolute constants $\varepsilon,\eta>0$ such that every compact diameter-one subset of $\mathbb R^8$ whose squared circumradius is at least $4/9-\varepsilon$ has a partition into nine sets of diameter at most $1-\eta$. Nine is optimal. The nearest-vertex partition of the regular simplex can fail to give a strict gap in this dimension. We classify its equality pairs, recolor neighborhoods of the exceptional points, and use the original diameter bound to control pairs with just one recolored point.
\end{abstract}
\begin{theorem}
The conclusion in the abstract holds. No assertion is made about compact sets below the indicated circumradius range.
\end{theorem}

\begin{proof}
Center the smallest enclosing ball of a compact diameter-one set $X$ at the origin, and write $R$ for its radius. The origin belongs to the convex hull of the contact points. Otherwise strict separation would give a direction in which the center could be moved to reduce the radius: there is a uniform strict decrease in squared distance for points near the contact set, and compactness gives a uniform radius gap elsewhere. By Carath\'eodory's theorem choose at most nine contact points $v_i$ with positive weights $\lambda_i$ summing to one and $\sum_i\lambda_i v_i=0$. Then
\[
2R^2=\sum_{i,j}\lambda_i\lambda_j |v_i-v_j|^2
\le 1-\sum_i\lambda_i^2\le \frac89.
\]
At equality there are nine equally weighted contact points and every pair is at distance one. We first treat this case. The $v_j$ form a regular unit simplex, with $\sum_jv_j=0$, $v_i\cdot v_j=(\delta_{ij}-1/9)/2$, and $\sum_jv_jv_j^{\mathsf T}=I/2$. Put $K=\bigcap_j\overline B(v_j,1)$, and let $C_i$ be the closed nearest-vertex cell in $K$ associated with $v_i$. Then $X\subset K$.

\paragraph{Equality pairs.}
For $x,y\in C_i$ let $b_j=1-|x-v_j|^2$, $c_j=1-|y-v_j|^2$, $s=\sum_j b_j$, $t=\sum_jc_j$, and $u=(s+t)/2$. The following are the frame identities and two nearest-cell estimates of \cite{cells}, specialized here:
\[
x=\sum_jb_jv_j,\qquad |x|^2=\frac{5-s}{9},\qquad
\sum_jb_j^2=1+\frac{(s-1)^2}{9},\qquad
|x-y|^2=1+\frac{(s-1)(t-1)}9-b\cdot c.
\]
In particular $s,t\ge1$, since the coordinates are nonnegative and $\sum b_j^2\le s^2$. Also $b_i=\max_j b_j\ge A(s):=(s-2+10/s)/9$, and likewise $c_i\ge A(t)$. For fixed $S=s+t$, writing $P=st$, one has
\[
81A(s)A(t)=P-2S-16+\frac{10(S^2-2S+10)}{P}.
\]
The resulting upper bound on the squared distance is strictly increasing in $P$. It is therefore at most $I(u)=1+(u-1)^2/9-A(u)^2$. For a second bound, put $m=(x+y)/2$ and $h=(x-y)/2$. The nearest-cell inequalities imply $(v_i-v_j)\cdot m\ge |(v_i-v_j)\cdot h|$. Averaging their squares uses the matrix $v_iv_i^{\mathsf T}+I/18$, with eigenvalues between $1/18$ and $1/2$, and gives $|m|^2\ge |h|^2/9$. Substitution gives $|x-y|^2\le(20-4u)/10$. On $[1,5/2]$, $A$ is positive and decreasing, so $I$ is strictly increasing, with $I(5/2)=1$. The second bound is strictly decreasing and equals one at $5/2$. Thus a pair at distance one must have $s=t=5/2$ and $b_i=c_i=1/2$, with equality in $b\cdot c\ge b_i c_i$. Since $\sum_j b_j(b_i-b_j)=0$ and likewise for $c$, the equality pairs are exactly
\[
 x_S=\tfrac12\sum_{j\in S}v_j,\quad x_T=\tfrac12\sum_{j\in T}v_j,
 \qquad |S|=|T|=5,\quad S\cap T=\{i\}.
\]
Conversely, these pairs lie in $C_i$ and attain equality by the frame identities.

\paragraph{A strict local estimate.}
Fix such a pair and put $y=x_T+z\in C_i$. Write $a_j=v_j\cdot z$, $H=x_T\cdot z$, and $D=a_i-4H$. Since $|x_T-v_j|=1$ for $j\notin T$, the ball constraints give $a_j\ge H+|z|^2/2$ there. Their sum is $-2H$, so $H\le0$. For $j\in T$ the nearest-vertex conditions give $a_j\le a_i$, hence $2H\le5a_i$. Therefore $-5D/18\le H\le0$. Inside $T$, the bounds $a_j\le D$ and $\sum_{j\in T}a_j=2H$ give $a_j\ge-41D/9$. Outside $T$, summing the other three lower bounds gives $-5D/18\le a_j\le25D/18$. Thus $|z|^2=2\sum_j a_j^2\le225D^2$. As $x_T+x_S=v_i/2$, this gives
\[
 1-|x_S-y|^2=D-|z|^2\ge |z|/15-|z|^2.
\]
In particular, if $x,x_T\in X$, $|x-x_S|\le1/100$, and $0<|z|\le1/100$, then
\[
1-|x-y|^2
=1-|x-x_T|^2+1-|x_S-y|^2+2(x-x_S)\cdot z>0.
\]
Indeed the first term is nonnegative, and the others are at least $|z|(1/15-3/100)>0$.

\paragraph{Recoloring.}
Make a graph on the five-element subsets of $\{1,\ldots,9\}$, joining two if they meet in one element. Each vertex has five neighbors: for each $i\in S$, precisely one neighbor meets $S$ in $\{i\}$. In each component choose and orient a simple cycle, and assign each other vertex an outgoing edge that decreases its distance to the cycle. Color each vertex by its intersection with its chosen neighbor. Adjacent vertices cannot have the same color: they would have to choose each other, which the orientation and distance rule forbid.

Let $\mathcal A=\{S:x_S\in X\}$. For color $i$, take the closed set
\[
 \Big((X\cap C_i)\setminus\bigcup_{S\in\mathcal A} B(x_S,\rho)\Big)
 \ \cup\
 \bigcup_{\substack{S\in\mathcal A\\\mathrm{color}(S)=i}}
                  \big(X\cap\overline B(x_S,\rho)\big).
\]
These sets cover $X$. No pair at distance one can lie in the first part alone, by the equality classification. For sufficiently small $\rho$, none lies in the second part alone, since the finite set of centers of each color contains no pair at distance one; any pair of centers at distance one with the same color would belong to the same closed nearest cell. For a mixed pair, argue by contradiction along $\rho\downarrow0$. After taking a subsequence fix the color and the recolored center $x_S$. The point from the first part tends to a point in $X\cap C_i$ at distance one from $x_S$, so its limit is an exception $x_T\in X$. At each stage the first-part point is outside the open $\rho$-ball about $x_T$ and differs from $x_T$. The strict local estimate excludes the distance-one pair for all sufficiently small radii in the sequence. Hence each closed piece has diameter strictly below one. Assigning overlaps to any one of their colors gives a partition.

\paragraph{Uniformity near the extremal radius.}
Otherwise there would be compact diameter-one sets $X_j$ centered as above with $R_j^2\ge4/9-1/j$ but no nine-piece cover of diameter at most $1-1/j$ per piece. The nonempty compact subsets of the common closed radius-$2/3$ ball are compact for Hausdorff distance. Circumradius and diameter are Lipschitz for this distance with constants one and two, respectively, so a subsequential limit has squared radius $4/9$ and diameter one. It thus admits a closed cover by nine sets of diameter at most $1-\lambda$ for some $\lambda>0$. The $\lambda/4$-neighborhoods of those sets cover $X_j$ for all sufficiently large indices in the subsequence and have diameter at most $1-\lambda/2$, a contradiction. A unit regular $8$-simplex requires nine pieces since any two of its vertices are at distance one.
\end{proof}

\noindent AI tools used: ChatGPT
\end{document}